\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\definecolor{ink}{HTML}{144D64}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Macroscopic spin flips at small normalized energy in the two-dimensional Edwards-Anderson model},pdfauthor={Yan Ru Pei},pdfsubject={Working paper, v1},pdfkeywords={Edwards-Anderson model, Gaussian spin glass, ground state, excitations, site overlap}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Ent}{\mathsf H}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\paperdoi}{\\[3pt]\small\doi{10.5281/zenodo.25442545}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\dist}{dist}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother
\title{\bfseries Macroscopic spin flips at small normalized energy\\in the two-dimensional Edwards--Anderson model}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA\quad
\href{https://orcid.org/0000-0002-6999-3691}{\small ORCID 0000-0002-6999-3691}}
\date{\normalsize December 2026\quad Working paper, v1\paperdoi}
\begin{document}
\maketitle
\begin{abstract}
In the zero-field Edwards--Anderson model on a square with independent
standard Gaussian couplings, we prove that one can overturn nearly half
the unpinned spins of a ground state at an energy cost that is negligible
compared with the square root of the number of boundary edges, in probability
as the square grows. This answers a question of Chatterjee in dimension two.
The boundary can be free, periodic or pinned in advance. Any fixed number of
configurations with small pairwise absolute site overlaps can be realized as
ground states by separate perturbations of vanishing Euclidean norm.
The proof uses a sublinear entropy bound for ground-state spins on a line
and a Gaussian maximum over a short list of spin patterns.
A separate result for a free square gives a connected flip with connected
complement, both of macroscopic diameter, with normalized cost of order
at most the inverse square root of the side length in probability.
\end{abstract}

\section{The cost of overturning half the spins}

Let $\Lambda_L=\{1,\ldots,L\}^2$, with nearest-neighbor edges. Use free
boundary conditions, periodic boundary conditions, or fix the spins on
the outermost layer in advance. In the periodic case include the wrap edges.
Let $D$ be the set of unpinned sites and $n=|D|$. Write
$\sigma_e=\sigma_x\sigma_y$ for $e=xy$. The couplings $J_e$ are
independent standard Gaussians. A ground state $\sigma$ maximizes
$\sum_e J_e\sigma_e$ over the allowed spins. Almost surely the maximizer
is unique up to a global reversal when there are no pins, and unique with
pins. Indeed any two configurations with different edge products have
different scores almost surely.

For $A\subset D$ let $\partial A$ contain the edges with exactly one
endpoint in $A$, including any such edges to pins. Overturning $A$ costs
\[
 \Delta_J(A)=2\sum_{e\in\partial A}J_e\sigma_e.
\]
Chatterjee \cite[Theorem 4 and Corollary 2]{Ch} showed that among regions
of size between $n/4$ and $3n/4$ the smallest ratio
$\Delta_J(A)/|\partial A|$ is $O_{\Prob}(\sqrt{\log L/L})$. He asked
whether the cost can be small even on the square-root scale
\cite[p.~7]{Ch}. The next theorem gives such a region in two dimensions.

\begin{theorem}\label{main}
For each of the three boundary conditions,
\begin{equation}\label{eq:balance}
 \min_{\varnothing\ne A\subsetneq D}
 \left(\left|1-\frac{2|A|}{n}\right|+
             \frac{\Delta_J(A)}{\sqrt{|\partial A|}}\right)
 \ \xrightarrow[L\to\infty]{\Prob}\ 0 .
\end{equation}
The pins may be any deterministic sequence.
\end{theorem}

The normalization has a geometric meaning. For the two fixed configurations
before and after the flip, their equal-score hyperplane in coupling space is
at distance $\Delta_J(A)/(2\sqrt{|\partial A|})$ from $J$. The normal has
length $2\sqrt{|\partial A|}$. Equivalently, adding fresh independent
Gaussian noise of standard deviation $\epsilon$ to each bond changes this
fixed score difference by a centered Gaussian of standard deviation
$2\epsilon\sqrt{|\partial A|}$, conditionally on $J$ and the chosen flip.

There are two obstacles. The original ground state already depends on the
couplings. For a region fixed in advance the probability that the cost is
below a small constant times $|\partial A|$ is exponentially small in
$|\partial A|$ by \cite[Theorem 5]{Ch}. And even a low cost per edge must
be multiplied by $\sqrt{|\partial A|}$ to reach the desired ratio.
Already for boundaries of length comparable to $L$, the earlier upper
bound would then give only $O_{\Prob}(\sqrt{\log L})$.

We prove a stronger proximity statement. For two configurations put
$q(s,t)=n^{-1}\sum_{x\in D}s_xt_x$.

\begin{theorem}\label{many}
Fix an integer $m\ge1$ and $0<\eta<1$. With probability tending to one
there exist $\sigma^0,\ldots,\sigma^m$, starting with the original ground
state, such that
\[
 |q(\sigma^i,\sigma^j)|\le\eta\quad(i\ne j),\qquad
 \sigma^i\text{ maximizes the score at some }J^i,\quad
 \norm{J^i-J}_2\le\eta .
\]
Here $J^0=J$ and the boundary conditions are unchanged.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{main} from Theorem~\ref{many}]
Take $m=1$ and flip the disagreement set $A$ of the two configurations.
The first summand in \eqref{eq:balance} is at most $\eta$. Optimality of
$\sigma^1$ at $J^1$ gives $\sum_{\partial A}J^1_e\sigma^0_e\le0$, hence
\[
 0\le\Delta_J(A)\le 2\sum_{e\in\partial A}(J_e-J^1_e)\sigma^0_e
     \le 2\eta\sqrt{|\partial A|}.
\]
The sum in \eqref{eq:balance} is at most $3\eta$ with high probability for
every fixed $\eta>0$ sufficiently small.
\end{proof}

The perturbations in Theorem~\ref{many} may depend on the original sample
and on the desired configuration. We do not prescribe their law. The cost
is always evaluated at $J$. In the volume range of Chatterjee's question
the boundary has at least $cL$ edges. Indeed, either a positive fraction of
unpinned rows are mixed or there are constant rows of both kinds and
every column crosses. Thus the same region has cost per edge
$o_{\Prob}(L^{-1/2})$. Its absolute cost need not tend to zero on the
strength of this estimate.

Connectivity entails a different constraint. Write the horizontal span
of a set as the difference between its largest and smallest first coordinates.

\begin{theorem}\label{span}
In a free square, fix a site on the left and a site on the right.
There is a flip separating them such that both shores are connected,
both have horizontal span at least $L/4-1$, and
\[
 \frac{\Delta_J(A)}{\sqrt{|\partial A|}}=O_{\Prob}(L^{-1/2}),
 \qquad \frac{\Delta_J(A)}{|\partial A|}=O_{\Prob}(L^{-1}).
\]
These bounds have exponential tails on the indicated scales. The choices
may depend on the terminal pair. This statement imposes no area constraint.
\end{theorem}

The proof of Theorem~\ref{many} uses one fact specific to the plane.
Given the entire disorder, the conditional entropy of the spins on a line
of length $r$ in the stationary ground law is $o(r)$. We prove this in
Section~\ref{sec:line}. First we explain how this fact lets us choose a
macroscopic flip. Hiding the couplings on many nested cuts leaves a short
list of likely spin patterns in the remaining bulk. Each cut gives an
independent sign reversal of the hidden variables. A Gaussian maximum
uses all these reversals while charging only the logarithm of the list size.
Section~\ref{sec:connected} proves Theorem~\ref{span} directly on a finite
graph.

\section{Choosing a label by a Gaussian maximum}\label{sec:choice}

Let $z$ have independent standard normal coordinates. Let $V$ be a finite
nonempty subset of the unit ball of $\R^a$. Each $v\in V$ has a nonempty
closed set $S_v$ in $z$-space. We want to select a label whose set is
near $z$ while keeping its correlations with prescribed test vectors small.

\begin{lemma}\label{choice}
For each of several disjoint blocks $B$ of coordinates, let $R_B$ negate
that block. Suppose there is a diagonal sign matrix $T_B$ with
$T_B V=V$ and $R_B S_v=S_{T_Bv}$. Each label coordinate must change sign
for at least $k\ge1$ blocks. With $g$ an independent standard Gaussian in
$\R^a$ and $\lambda>0$, let $v_*$ maximize
\[
 F_g(z)=\max_{v\in V}\big\{g\cdot v-\lambda\dist(z,S_v)\big\}.
\]
Then $H(z)=\E_g v_*$ satisfies
\begin{equation}\label{eq:choice}
 \E_z\norm{H(z)}^2\le \pi^2\lambda^2/(4k).
\end{equation}
\end{lemma}

\begin{proof}
At each $z$ the maximizing label is unique for almost every $g$. Integrating
the piecewise affine maximum by parts in $g$ gives
$H_i(z)=\E_g[g_i F_g(z)]$. Also $F_g(R_Bz)=F_{T_Bg}(z)$, so
$H(R_Bz)=T_B H(z)$.

Convolve $F_g$ in $z$ with a smooth radial probability kernel supported in
the ball of radius $\delta$ and form $H^\delta$ by the same integral.
The symmetries persist. The distance penalty makes $F_g$ globally
$\lambda$-Lipschitz in $z$, so its smoothing has gradient norm at most
$\lambda$. This bound justifies differentiating the integral. Bessel's
inequality for the orthonormal functions $g_i$ gives at each $z$
\begin{equation}\label{bessel}
 \sum_i\norm{\nabla H_i^\delta}^2
   =\sum_j\sum_i\big(\E_g[g_i\partial_j F_g^\delta]\big)^2
   \le \E_g\norm{\nabla F_g^\delta}^2\le\lambda^2 .
\end{equation}

For a smooth function $h$ odd under $R_B$ with derivatives of polynomial
growth, rotate the block from $z_B$ to $-z_B$ via
$z_B\cos t+z'_B\sin t$, $0\le t\le\pi$, with an independent copy $z'_B$.
Its velocity is a standard Gaussian independent of the full current point.
The increment is $-2h(z)$. Cauchy--Schwarz in time and expectation give
\begin{equation}\label{rotate}
 4\E h^2\le\pi^2\E\norm{\nabla_B h}^2 .
\end{equation}
Sum \eqref{rotate} over the reversing blocks of each $H_i^\delta$ and
then over $i$. Disjointness and \eqref{bessel} bound the result by
$\pi^2\lambda^2$ on the right. The smoothed $H^\delta$ converges to $H$
since $H$ is continuous by the integral formula. It is bounded by one,
so letting $\delta$ decrease to zero proves \eqref{eq:choice}.
\end{proof}

\section{From a short list to many ground states}\label{sec:tiles}

Write $\nu$ for the unique translation-invariant joint law of iid
standard Gaussian disorder and one ground configuration on $\Z^2$,
and $\mu_J$ for its conditional spin law. Existence and uniqueness here
are the zero-temperature case of \cite[Theorem 1]{Stationary}, which
applies since the standard normal density is even and log-concave.
A ground configuration on the plane is one for which no finite spin
change increases the score. Uniqueness of the joint law leaves open
whether $\mu_J$ is concentrated on a single spin-reversed pair.

We use natural logarithms. Conditional Shannon entropy $\Ent(X\mid Y)$
includes the average over $Y$. The planar input, proved in
Section~\ref{sec:line}, is
\begin{equation}\label{line}
 \Ent_\nu(\sigma_{I_b}\mid J)=o(b)
\end{equation}
for an interval $I_b$ of $b$ sites in either coordinate direction.

\subsection{Visible bonds determine a short list}

Fix $m,\eta$ as in Theorem~\ref{many}. Choose an integer $K$ so large
that $2/K^2<\eta^2/(16m)$. Divide each coordinate of the unpinned square
into $K$ consecutive intervals as equal in size as possible. This gives
$K^2$ rectangular tiles. Put
\[
 d=\left\lfloor\frac{\eta L}{200K}\right\rfloor .
\]
For each tile and each integer $d\le j\le2d$, delete $j$ layers from all
four sides and take the edge boundary of the resulting rectangle.
Hide exactly the couplings $z$ on these cuts, and denote the visible ones
by $w$. The cuts lie inside the tiles even for periodic boundaries.
They are edge-disjoint since a nearest-neighbor step changes depth by at
most one.

\begin{lemma}\label{core}
In each tile one can select a deterministic rectangular core with each
side inset by between $3d$ and $4d$ sites from its tile side, so that
the joint entropy of all core boundary spins of $\sigma^0$ given $w$
is $o(L)$.
\end{lemma}

\begin{proof}
When there are no pins choose the global sign fairly. For a vertical side
consider each candidate column, trimmed by $3d$ sites at the top and
bottom of the tile. Their union is a rectangle with both dimensions of
order $L$, at distance at least $d-2$ from the hidden edges and far from
the outer boundary. Use the analogous segments for horizontal sides.

Recenter at a uniform site of any one such rectangle. The joint laws of
the translated couplings and spins are tight locally by the Gaussian
marginals and finite spin alphabet. Every local limit is stationary since
the relative size of the symmetric difference with a fixed translate
vanishes. The limit has iid Gaussian disorder and satisfies every finite
ground inequality, by closedness and the increasing distance from the box
boundary. This holds for any sequence of prescribed pins. Uniqueness of
$\nu$ identifies the limit.

Consider the mean over the candidate segments of the entropy given $w$,
divided by the common segment length $\ell$. Fix $b$ and split each
segment into strings of length $b$ with at most $2b$ sites left over.
Average over the $b$ starting offsets. Subadditivity counts each possible
full string with weight $1/b$ and leaves an error at most $2b\log 2/\ell$
in the normalized bound. For each string weaken the conditioning to a
finite quantization of the bonds within a fixed radius of its start, all
visible for large $L$. Concavity of conditional entropy bounds the average
of the resulting string entropies by the entropy for the mixture over
their starting sites.

The excluded starts form a vanishing fraction. With Gaussian-null bin
boundaries, local convergence gives an upper limit of
$\Ent_\nu(\sigma_{I_b}\mid\text{quantized local bonds})/b$ for the
normalized mean. Increase the finite partitions and radii to generate
the full disorder. Bounded martingale convergence of the conditional
probabilities gives $\Ent_\nu(\sigma_{I_b}\mid J)/b$. Let $b\to\infty$
and use \eqref{line}. In each candidate rectangle select a segment with
entropy no greater than its mean. The selected segments cover the core
boundaries, and their number is fixed. Subadditivity proves the claim.
\end{proof}

Write $U$ for the union of the cores. For all large $L$ each core has
size at most $2n/K^2$, and $|D\setminus U|\le\eta n/4$ by the choice
of $d$. For a spin pattern $s$ introduce the vector
\[
 v(s)=\big(s_xs_y/n\big)_{x,y\text{ in distinct cores}},
\]
using ordered pairs. Its norm is at most one. Given $w$ and a pinned rim,
the interior maximizing configuration in each core is unique almost surely,
simultaneously for all rims. The internal edges are visible, and two
different fillings give different edge products on a connected rectangle
with fixed boundary. Thus
\[
 h_L=\Ent(v(\sigma^0)\mid w)=o(L).
\]

For fixed $w$ keep the labels of conditional probability at least $e^{-b_L}$,
where $b_L=\sqrt{L(1+h_L)}=o(L)$. The list has at most $e^{b_L}$
elements. In the joint law the actual label is omitted with probability
at most $h_L/b_L=o(1)$ by Markov's inequality applied to its negative log
conditional probability.

For a listed $v$ let $S_v$ consist of all $z$ admitting some maximizer with
label $v$, including ties. These are nonempty finite unions of closed
polyhedra. Distances are jointly measurable in $(w,z)$ since the
optimization inequalities are closed and an auxiliary hidden vector within
a fixed distance of $z$ ranges over a locally bounded set. For almost all
$w$ the original label is unique for almost every $z$ by Fubini.
Reversing the couplings in one hidden cut is exactly compensated by flipping
the spins inside it. This preserves the boundary condition and negates
precisely those label coordinates with one endpoint in that tile's core.
It permutes both the list and the sets $S_v$ as in Lemma~\ref{choice}
because the conditional Gaussian law is invariant. Every coordinate changes
sign for at least $d$ disjoint blocks.

\subsection{Choosing the configurations}

\begin{proof}[Proof of Theorem~\ref{many} assuming \eqref{line}]
Use Lemma~\ref{choice} conditionally on $w$ with
$\lambda=(Lb_L)^{1/4}$, setting $H=0$ on empty lists. Since
$b_L=o(\lambda^2)$ and $\lambda^2=o(L)$, we have
$\E\norm{H}^2=o(1)$. With probability tending to one the actual label is
listed and $\norm{H}<\eta^2/(16m)$. Fix such a sample.

Except on an event of $g$-probability at most
$2\exp(b_L-\lambda^2\eta^2/8)=o(1)$, all listed scores $|g\cdot v|$
are at most $\lambda\eta/2$, by the Gaussian tail bound and a union bound.
The original label has zero penalty. Comparing it with the maximizing
label shows that $\dist(z,S_{v_*})\le\eta$ on this event.

For any test configuration $s$, set $Q_s(v)=v(s)\cdot v+2/K^2$.
Expanding a square gives
\[
 Q_s(v(t))\ge
 \left(\frac1n\sum_{x\in U}s_xt_x\right)^2,
\]
since the sum of the squares of the core sizes divided by $n^2$ is at
most $2/K^2$. For any family of at most $m$ tests,
\[
 \E_g\sum_s Q_s(v_*)\le m(\norm{H}+2/K^2)<\eta^2/8 .
\]
By Markov's inequality there is a label for which this sum is at most
$\eta^2/4$ and the distance is at most $\eta$. A maximizing configuration
at a closest point has absolute overlap at most $\eta/2+\eta/4<\eta$
with every test, counting the omitted sites as well.

The good sample was fixed before specifying the tests. Start with
$\sigma^0$, append the configuration just found, and repeat with all
previous configurations as tests. Each step measures distance from the
same original disorder. This gives the required family.
\end{proof}

\section{Sublinear entropy of a ground-state line}\label{sec:line}

We now prove \eqref{line}. The key comparison is between two ways to
produce many patterns in a large box. Switching between two ground
configurations gives a large number of patterns if the line entropy is
large. Independence of the continuous couplings limits how many such
patterns can lie close to the optimum.

\subsection{Paying for one color in an annulus}

Sample $\sigma,\tau$ independently given $J$ from $\mu_J$ and color
each site by $\sigma_x\tau_x$. Almost surely there is at most one infinite
plus cluster. To see this, take a subsequential joint limit of the
couplings and a periodic ground pair, lifted by a fair overall sign.
The resulting one-sample law is stationary and supported on ground
configurations, hence equals $\nu$. Its disintegration on pairs is a
periodic zero-temperature metastate.

We use the single-wall alternative of Newman and Stein
\cite[Theorem 1 and Proposition 1]{NS}. For two independent samples of
this metastate at the same disorder the pairs agree or the duals of
the edges between opposite colors form one doubly infinite simple path.
The Gaussian law has the symmetry, continuity and unbounded support
required here. For the super-satisfaction step of \cite[p.~17]{NS}
we use the spanning-forest correction in \cite[Part III]{Forest}.
The relevant observation is that a cut avoiding a spanning forest of
the prescribed exit edges avoids all of them, since each remaining edge
has its endpoints joined by the forest. Thus one need only enforce the
forest constraints in that step.

If the coloring is nonconstant, each component of either color has a
nonempty boundary. Its dual boundary has even degree at every dual
vertex, by parity around a face, and is contained in the single path.
It must therefore be the entire path. Distinct plus components cannot
both be incident to the same boundary edge. This proves the required
uniqueness.

Take concentric lattice squares of sides $r,2r,3r$, rounding to integer
coordinates. A traversal runs from the inner square to the outer rim.
For a chosen color remove edges with both endpoints of that color,
strictly inside the intervening annulus, to prevent any traversal of that
color. Pay $|J_e|$ for each removed edge. Let $W_r$ be the least cost,
minimizing also over the choice of color after seeing the samples.

\begin{lemma}\label{annulus}
$\E W_r=o(r)$.
\end{lemma}
\begin{proof}
On the translation-invariant event that there is no infinite plus cluster,
remove the plus edges leaving the middle square whose inside endpoint is
connected in plus to distance at least $r/4$. Every plus traversal uses
such an edge for large $r$. There are $O(r)$ possible exits. By
stationarity the expected cost per possible exit on this event tends to
zero by dominated convergence, since $|J_e|$ is integrable.

Let $F$ be the event that there is a unique infinite plus cluster. On $F$
we block minus traversals. Place waypoints around the middle square,
including the corners, with spacings between $s$ and $2s$ for an integer
$s$ fixed as $r$ increases. At each waypoint choose a nearest site of
the infinite plus cluster within graph distance $u$ if available, breaking
ties by a fixed ordering of offsets. Otherwise use the waypoint itself.

For consecutive waypoints, join their representatives by a plus path
within the Euclidean $R$-neighborhood of the straight segment whenever
both searches succeeded and such a path exists, with $R\ge2u$. On
failure use shortest paths back to the waypoints and the segment itself.
For fixed $s,u,R$ and large $r$ this gives a closed walk in the annulus
winding once around the inner square. Indeed each piece can be deformed
linearly to its segment in the convex neighborhood, with the same
endpoint motions for adjacent pieces. No simplicity of the walk is
needed. By planarity every minus traversal meets the walk at a vertex,
which must be on a failed piece. Delete the incident minus edges there.

The connectors and their incident edges are contained in two deterministic
balls of radius $u+1$ per segment, of total expected weight $O((u+1)^2)$.
For the straight portions on failure, truncate the weights at $B$ and
bound the excess without a failure indicator. The expected cost on $F$
divided by $r$ is bounded by a constant times
\[
 \frac{(u+1)^2}{s}
 + B\sup_{\text{segments}}\Prob(F\text{ and the segment fails})
 + \E\big[|J_e|\mathbf1_{\{|J_e|>B\}}\big].
\]
For fixed $s,u$ there are finitely many segment types up to translation.
As $R\to\infty$, successful searches give two points joined by a finite
plus path on $F$. The limiting failure probability is at most twice
the probability of $F$ with no infinite-cluster point within $u$ of the
origin. Take successive upper limits in $r,R,s,u,B$, in that order.
This proves the bound. The comparison walk can use the full plane even
though the minimum $W_r$ is a function of finite data.
\end{proof}

After a minimizing deletion, let $A$ be the union of the chosen color
components meeting the inner square. They miss the outer rim. Flip $A$
in both configurations. In the inner square the first configuration is
now $\tau$ or $-\tau$, depending on the chosen color. On edges leaving
$A$ whose endpoints have opposite colors the two energy changes cancel.
Every same-color exit is a deleted edge and contributes at most $4|J_e|$
to their sum. Each individual cost is nonnegative by ground optimality.
In particular the first configuration realizes all the inner edge
products of $\tau$ at cost at most $4W_r$.

\subsection{Counting patterns near a random maximum}

\begin{lemma}\label{binary}
Let $\varnothing\ne S\subseteq\{-1,1\}^a$ and let $u_v$ be arbitrary
fixed real numbers. For independent real $Z_i$ with densities bounded by
one, write $X_v=u_v+v\cdot Z$. For every $s>0$,
\[
 \E G_s(X)\le(1+1/s)^a,\qquad
 G_s(X)=\sum_{v\in S}\exp\{s(X_v-\max_{w\in S}X_w)\}.
\]
\end{lemma}
\begin{proof}
Induct from $a=0$. For each prefix of length $a-1$ keep the larger of
the available last-sign terms, counting ties once. Given $Z_a$, their
sum after normalization equals $G_s$ on the prefixes with modified fixed
offsets. Its expectation is bounded by $(1+1/s)^{a-1}$.

For the remaining terms first fix the other coordinates. If both signs
occur, the two sign-specific maxima are $A_++Z_a$ and $A_--Z_a$, with
gap $2|Z_a-b|$ for $b=(A_--A_+)/2$. At every prefix having both signs,
the smaller term is at most the term of the globally losing sign. Summing
over that sign gives an upper bound of $e^{-2s|Z_a-b|}$ times $G_s$ for
that sign alone with the last coordinate removed. On either losing
half-line the integral of the exponential against the density is at most
$1/(2s)$. The two residual expectations are bounded by induction. If only
one sign occurs there is no remainder. Adding the bounds gives the result.
\end{proof}

\subsection{Packing independent line samples}

For a vertical interval $I_r$, take a square of side $N=j(3r+4)$ on the
plane. Place $j^2$ copies of the three-square construction in it, with
gaps between copies and an untouched outer layer. Keep one base sample
$\sigma$ and use a separate independent $\tau_i$ for each copy, all
conditionally independent at fixed $J$. Make the first flip described
above in each copy. The changes do not interact, so their total cost is
at most $4\sum_i W_{r,i}$.

In each inner square record the $r-1$ successive edge products along
one vertical interval of $r$ sites. Call the complete string $Y$, of
length $a=j^2(r-1)$. These products come from the independent samples
$\tau_i$. At most one sign bit per interval is lost. Thus
\begin{equation}\label{lower}
 \Ent(Y\mid J)\ge j^2\big(\Ent_\nu(\sigma_{I_r}\mid J)-\log 2\big).
\end{equation}

For each possible string $b$ of spins on the outer layer, let $X_{b,y}$
be the maximum score inside the large square subject to these pins and
the prescribed products $y$. Omit infeasible strings. Given all bonds
except the recorded edges, these scores have the form of
Lemma~\ref{binary}, with one independent Gaussian coordinate per product.
Consequently $\E G_s(X_{b,\cdot})\le (1+1/s)^a$ for every fixed $b$.

For the actual random outer spins $B$ of $\sigma$, the base sample
maximizes the score under those pins by ground optimality. The string
$Y$ therefore has deficit at most $4\sum_i W_{r,i}$ at pins $B$. At
fixed disorder compare the conditional law of $(B,Y)$ with the weights
$\exp\{s(X_{b,y}-\max_c X_{b,c})\}$ normalized over \emph{all} feasible
pairs $(b,y)$. Nonnegativity of relative entropy and then Jensen give
\begin{align*}
 \Ent(Y\mid J)&\le\Ent(B,Y\mid J)\\
 &\le4sj^2\E W_r+\log\E\sum_b G_s(X_{b,\cdot})\\
 &\le4sj^2\E W_r+4N\log 2+a/s .
\end{align*}
Summing over pins avoids assuming independence of the actual boundary
from the recorded couplings. Combine with \eqref{lower}, divide by
$j^2r$, and send $j\to\infty$ and then $r\to\infty$ at fixed $s$.
Lemma~\ref{annulus} bounds the limiting upper entropy per site by $1/s$.
Let $s\to\infty$. The horizontal proof is identical. This proves
\eqref{line} and completes Theorems~\ref{main} and~\ref{many}.

\section{A connected flip between two terminals}\label{sec:connected}

We finish with a finite-graph argument independent of the planar entropy
estimate. On a finite connected simple graph without pins, a \emph{bond}
is a nonempty edge cut minimal under inclusion. Equivalently both shores
are connected. A disconnected shore has a component giving a smaller
cut, and a subcut of the original cut cannot split either connected shore.
Write $\Delta(C)=2\sum_{e\in C}J_e\sigma_e$ for a cut $C$.

\begin{proposition}\label{bond}
Let $x,y$ be separated by $k\ge1$ pairwise edge-disjoint cuts and let $M$
be their union. For independent standard Gaussian couplings put
\[
 D_*=\min_C\frac{\Delta(C)}{2\sqrt{|C\cap M|}},
\]
where $C$ runs over bonds separating $x,y$ and meeting $M$. Almost surely
in the couplings outside $M$, for every integer $p\ge1$,
\[
 \E[D_*^{2p}\mid J_{M^c}]\le(p!)^2\left(\frac{\pi^2}{4k}\right)^p.
\]
\end{proposition}

\begin{proof}
Fix the exterior couplings and write $z=J_M$. In this space let $S_\pm$
be the closed sets where some maximizer has $\sigma_x\sigma_y=\pm1$.
They cover the space, and negating any one of the $k$ cuts interchanges
them by flipping a shore. Hence both are nonempty. The signed distance
\[
 f(z)=\dist(z,S_-)-\dist(z,S_+)
\]
is odd under every such reversal and is $1$-Lipschitz. On each set only
one distance is needed. A segment between points on opposite sides passes
through the intersection, giving the same bound there.

Smooth $f$ by a radial probability kernel of radius $\delta$ as before.
Apply \eqref{rotate} to $f_\delta|f_\delta|^{p-1}$ and sum over the $k$
blocks. Since $\norm{\nabla f_\delta}\le1$, taking $\delta\downarrow0$
gives
\[
 4k\E_z |f|^{2p}\le\pi^2p^2\E_z |f|^{2p-2}.
\]
Uniform approximation and linear growth justify convergence. Iteration
gives the claimed moments for $|f|$.

At a sample with unique original ground pair, take a closest point $z'$
admitting an opposite-parity maximizer $\tau$ and let $J'$ use $z'$ on
$M$. The disagreement cut between $\sigma$ and $\tau$ separates $x,y$.
Partition it into disjoint bonds by repeatedly removing a minimal nonempty
subcut. Each remainder is a cut by closure under symmetric difference.
At least one of the bonds $C$ separates $x,y$, by parity along a path.
The same argument applied to any original separating cut also shows the
minimum is over a nonempty set.

On every edge of $C$ we have $\tau_e=-\sigma_e$. Optimality of $\tau$
against flipping a shore of $C$ gives $\sum_{e\in C}J'_e\sigma_e\le0$.
Strict optimality of the original pair therefore yields
\[
 0<\Delta(C)/2\le\sum_{e\in C\cap M}(J_e-J'_e)\sigma_e
 \le\sqrt{|C\cap M|}\,|f(z)|.
\]
This shows both that $C$ meets $M$ and that $D_*\le |f|$. Original
uniqueness holds conditionally almost surely for almost every exterior,
by Fubini.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{span}]
For $L\ge12$ take the cuts between columns $i$ and $i+1$ with
$\lceil L/3\rceil\le i\le\lfloor2L/3\rfloor$. There are at least $L/4$
such cuts. Take a minimizing bond in Proposition~\ref{bond}. Each shore
contains its terminal and an endpoint of a cut edge in the middle third.
Each therefore has horizontal span at least $L/4-1$ and by connectivity
occupies at least $L/4$ columns. If every row sees both shores there are
at least $L$ boundary edges. Otherwise a row of one shore forces a vertical
crossing in each column occupied by the other. In either case $|C|\ge L/4$.

By Markov's inequality and $p!\le p^p$, choosing $p$ a small constant
times the tail threshold, rounded down for large thresholds, gives
$\Prob(\sqrt{k}D_*>u)\le C_0e^{-c_0u}$ for $u\ge0$. Now
$\Delta(C)/\sqrt{|C|}\le2D_*$. The lower bound on $|C|$ gives the
second estimate as well.
\end{proof}

A union bound gives both estimates simultaneously for all left--right
terminal pairs at the cost of a factor $\log L$, choosing a bond for
each pair. A connected shore can have macroscopic span with only order
$L$ sites. Whether one can impose connectivity and the volume requirement
of Theorem~\ref{main} together is a separate question.

\paragraph*{Author's note.}
OpenAI Codex developed the arguments and drafted the paper at the author's
direction. Separate Codex reviewers checked the underlying proof notes.
The cited theorems are used as stated. This working paper has not undergone
human peer review. It is distributed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.


\begin{thebibliography}{9}
\bibitem{Ch}
S.~Chatterjee.
Spin glass phase at zero temperature in the Edwards--Anderson model.
Preprint, 2023, revised 2026.
\href{https://arxiv.org/abs/2301.04112v6}{arXiv:2301.04112v6}.

\bibitem{NS}
C.~M.~Newman and D.~L.~Stein.
Are there incongruent ground states in 2D Edwards--Anderson spin glasses?
\emph{Commun. Math. Phys.} \textbf{224} (2001), 205--218.
\doi{10.1007/PL00005586}.
References to pages and numbering follow
\href{https://arxiv.org/abs/cond-mat/0103395v2}{arXiv:cond-mat/0103395v2}.

\bibitem{Forest}
Y.~R.~Pei.
Pseudo-rungs on a single domain wall, and other results on two-dimensional
Edwards--Anderson ground states.
Zenodo preprint, 2026. \doi{10.5281/zenodo.24178493}.

\bibitem{Stationary}
Y.~R.~Pei.
A unique stationary law for the couplings and one spin sample in the
Edwards--Anderson model.
Zenodo preprint, 2026. \doi{10.5281/zenodo.25126003}.
\end{thebibliography}
\end{document}